\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{nelement}{2209}
  \pdfglyphtounicode{nequal}{2260}
\fi
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\@maketitle}{\vskip 2em}{\vskip .4em}{}{}
\patchcmd{\@maketitle}{\vskip 1.5em}{\vskip .8em}{}{}
\patchcmd{\@maketitle}{\vskip 1em}{\vskip .25em}{}{}
\patchcmd{\@maketitle}{\vskip 1.5em}{\vskip .5em}{}{}
\makeatother
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Arithmetic rigidity of cyclic polygons}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Arithmetic rigidity of cyclic polygons and the Buchholz--MacDougall conjectures},
  pdfkeywords={Cyclic polygons, rational distances, circumradius, complex fibres, square classes, rational dissections}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\allowdisplaybreaks[2]
\begin{document}
\lefthyphenmin=2\relax
\righthyphenmin=3\relax
\title{Arithmetic rigidity of cyclic polygons and the Buchholz--MacDougall conjectures}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Let $P$ be a strictly convex cyclic polygon with area $K$, circumradius $R$ and vertex distances $d_{ij}$. For every real subfield $L$ containing the squared side lengths, we prove that $L(K^2)=L(d_{ij}^2:i<j)$ and $R^2\in L(K^2)$. The key step is to determine the complex fibre of the radial closure equations at the geometric value of $K^2$. It consists of two reduced points, one for each orientation of $P$. We exclude nonreal solutions by projecting complex half-angles to a real closed chain and applying a strict area bound. The argument allows repeated side lengths, diameter edges and exterior circumcentres. For rational sides and rational area, we deduce both decomposability conjectures of Buchholz and MacDougall and prove that their generalized Eulerian construction is exhaustive. We also characterize the two possible degrees of $L(K^2)$ over $L(R^2)$ and, for integer sides and rational area, determine sharp local bounds on the denominators of squared chord lengths.
\end{abstract}


\section{Introduction}\label{sec:introduction}
Buchholz and MacDougall \cite[Section~7.4, p.~47]{BM} conjectured that every cyclic polygon with rational sides and rational area admits a radial decomposition if the number of sides is odd, and a radial or quadrilateral decomposition if it is even. We prove both conjectures by identifying the field generated by all squared vertex distances. Over the field of squared side lengths, adjoining the squared area suffices to recover every squared distance.

Throughout, $P$ is a strictly convex cyclic $n$-gon, $n\geq3$, with distinct vertices $P_1,\ldots,P_n$ in counterclockwise order. Write $a_i=|P_iP_{i+1}|$ (indices modulo $n$), $d_{ij}=|P_iP_j|$, and let $K$ and $R$ denote its area and circumradius. For a real subfield $B$ and $x\in B^\times$, write $[x]$ for the class of $x$ in $B^\times/(B^\times)^2$.
\begin{theorem}[Arithmetic rigidity]\label{thm:main}
Let $L\subseteq\R$ be a subfield containing $a_1^2,\ldots,a_n^2$, and put $B=L(K^2)$. Then
\begin{equation}\label{eq:field}
 R^2\in B,\qquad B=L(d_{ij}^2:1\leq i<j\leq n).
\end{equation}
If $S$ is the signed area of any closed polygonal chain on the vertices of $P$, then $S/K\in B$. In particular, this holds for every triangle on these vertices. If $\delta=[4R^2K^2]\in B^\times/(B^\times)^2$, then
\begin{equation}\label{eq:class}
 [d_{ij}^2]=\delta^{j-i-1}\prod_{\ell=i}^{j-1}[a_\ell^2],\qquad
 \prod_{\ell=1}^n[a_\ell^2]=\delta^n.
\end{equation}
\end{theorem}
Each edge and the circumcentre form a \emph{radial wedge}. We call $P$ \emph{radially decomposable} over $L$ if every wedge has its side lengths and area in $L$. Following Buchholz and MacDougall \cite[Section~3]{BM}, we use signed areas for an exterior circumcentre and allow a diameter edge to give a degenerate triangle. A \emph{quadrilateral decomposition} over $L$ partitions $P$ into convex cyclic quadrilaterals with sides and areas in $L$. A chord has \emph{span} $m$ if it joins the endpoints of a boundary path of $m$ edges.

\begin{corollary}[Odd and even order]\label{cor:odd}
Let $L\subseteq\R$ be a subfield containing all $a_i$ and $K^2$. If $n$ is odd, then all vertex distances lie in $L$ and $R/K\in L$. If $n$ is even, then odd-span chords have lengths in $L$ and even-span chords have lengths in $(K/R)L$. In this case all vertex distances lie in $L$ if and only if $K/R\in L$.

Suppose in addition that $K\in L$. Then $P$ is radially decomposable over $L$ if and only if $R\in L$. For odd $n$ we always have $R\in L$. If $R\notin L$, then $n$ is even and $P$ admits a quadrilateral decomposition over $L$. In this case precisely the odd-span chords have lengths in $L$.
\end{corollary}

For $L=\Q$ and $K\in\Q$, Corollary~\ref{cor:odd} proves both conjectures. In particular, every cyclic pentagon with rational sides and rational area (a Robbins pentagon) has five rational diagonals. Buchholz and MacDougall \cite[Sections~4 and~5]{BM} had settled the quadrilateral case and shown that a Robbins pentagon has either zero or five rational diagonals. Brown and Buchholz \cite{BB} subsequently bounded the degree of each diagonal by four and studied the fields of the triangular subareas. For even $n$ and irrational $R$, the parity criterion classifies all rational dissections along vertex chords (Corollary~\ref{cor:dissection}). Corollary~\ref{cor:eulercomplete} proves that the generalized Eulerian construction of \cite[Section~7.3]{BM} is exhaustive.

\subsection*{From complex solutions to the distance field}
The ordered side lengths determine a convex cyclic polygon up to congruence. Yet a field embedding into $\C$ can take real coordinates to nonreal ones. How can we control the images of the metric data under such embeddings? Theorem~\ref{thm:fibre} determines the entire complex fibre of the radial equations at the geometric value of $K^2$. The only solutions are the two orientations of $P$, and both are reduced. This holds for every strictly convex specialization, including repeated side lengths and diameter edges.

To exclude nonreal solutions, we introduce complex half-angles $\alpha_i-\ii\beta_i$ with $\beta_i\geq0$ and separate signs for orientation. Closure and the reality of the signed area yield two relations among the $\beta_i$. If any $\beta_i$ is positive, these relations first rule out an exterior circumcentre. Projecting to the real parts of the half-angles then gives a closed real chain of absolute area $K$ in which no edge is longer and at least one is shorter. The strict area bound of Lemma~\ref{lem:max} rules out such a chain, even if it intersects itself.

Orientation reversal preserves the squared diameter and the ratio of each signed wedge area to the total signed area. These invariants therefore lie in $L(K^2)$ by Proposition~\ref{prop:descent}. Products of circle rotations give the squared distances, and a Gram matrix gives the reverse field inclusion. Reducedness also yields an explicit Gr\"obner basis for the specialized ideal (Theorem~\ref{thm:gb}).

\subsection*{Related results and further consequences}
Circumradius equations go back to M\"obius \cite{Mobius}. Svrtan \cite{Svrtan} surveys their development. Robbins' area polynomials \cite{Robbins94,Robbins95}, their monicity and degree theory \cite{Varfolomeev,Maley,Pak,Fedorchuk}, and Varfolomeev's equations for diagonals and radii address algebraicity over the side field. Theorem~\ref{thm:main} identifies the field generated by the squared metric data once the geometric area square is specified.

Existence, uniqueness and the fixed-length area maximum are classical \cite{Pinelis,KSS,MatsumotoEtAl}. Panina and Khimshiashvili \cite{PaninaKhim} study critical points of signed area. Euler's rational circle construction and its extensions \cite{BM,Sastry2005,Choudhry2020} furnish families of polygons with rational metric data.

For pentagons, Matsumoto et al.\ \cite[Lemma~1]{MatsumotoEtAl} and Brown and Buchholz \cite[Theorem~1]{BB} obtained a quartic equation for a diagonal. Appendix~\ref{sec:pentagon} gives an independent proof of rationality by showing that the geometric diagonal is the unique real root and has multiplicity two.

Theorem~\ref{thm:degree} relates the area and radius fields. We obtain
\[
 L(R^2)\subseteq L(K^2)=L(d_{ij}^2:i<j),\qquad [L(K^2):L(R^2)]\in\{1,2\}.
\]
Both degrees occur. The square classes of the nonzero squared radial parameters distinguish the two cases. The proof is related to the angle splitting theorem of Conway, Radin and Sadun \cite[Theorem~3]{CRS}. Section~\ref{sec:local} gives exact chord-denominator exponents and realizes prescribed valuation data at finitely many split primes simultaneously. Section~\ref{sec:boundaryexamples} shows why convexity matters and reports exact computational checks.

\section{Radial coordinates and an extremal lemma}\label{sec:geom}
Write $D=2R$, $t=D^2$, $s_i=a_i^2$, and denote the counterclockwise central angle of edge $i$ by $2\theta_i$. Thus
\begin{equation}\label{eq:angles}
0<\theta_i<\pi,\qquad \sum_i\theta_i=\pi,\qquad a_i=D\sin\theta_i.
\end{equation}
Define $u_i=D\cos\theta_i$ and $w_i=a_i u_i$. These are signed radial parameters; at most one $u_i$ is negative or zero. The shoelace formula at the circumcentre gives
\begin{equation}\label{eq:radial}
u_i^2+a_i^2=t,\quad w_i^2=s_i(t-s_i),\quad \sum_i w_i=4K,\quad
 \prod_i(u_i+\ii a_i)=-D^n.
\end{equation}
The centre is inside or on the boundary precisely when every $\theta_i\leq\pi/2$.

\paragraph{Uniqueness from the side lengths.}
Here is a direct proof of the uniqueness statement used below. Let $M=\max_i a_i$ and let $d\ge M$ be a candidate diameter. Put $\phi_i(d)=\arcsin(a_i/d)\in(0,\pi/2]$. If the centre belongs to the polygon, the equation is $\sum_i\phi_i(d)=\pi$; its left-hand side is strictly decreasing in $d$. If the centre is exterior, the unique obtuse half-angle must correspond to a unique longest side, say $a_j=M$: the other half-angles sum to $\pi-\theta_j<\pi/2$ and are each strictly smaller than this sum. The exterior equation is
\[
 \sum_{i\ne j}\arcsin(c_i\sin x)=x,
 \qquad c_i=a_i/M\in(0,1),\qquad x=\arcsin(M/d)\in(0,\pi/2).
\]
For $0<c<1$ the function $f_c(x)=\arcsin(c\sin x)$ has $f_c(0)=0$ and
\[
 f_c''(x)=-\frac{c(1-c^2)\sin x}{(1-c^2\sin^2 x)^{3/2}}<0
 \quad (0<x<\pi/2).
\]
Consequently $f_c(x)/x$ is strictly decreasing, and the sum of these ratios can equal one at most once. If it does so for $x<\pi/2$, its value at $\pi/2$ is strictly less than one. Equivalently $\sum_i\phi_i(M)<\pi$, so an interior or boundary-centre solution is then impossible. Conversely, an interior or boundary-centre solution requires $\sum_i\phi_i(M)\ge\pi$, which excludes an exterior solution. Once the diameter and the type of centre are fixed, every half-angle is fixed, including the possible unique diameter edge. This proves uniqueness up to congruence and proves that the area is independent of the ordering of the sides. No existence theorem is required here, since the polygons to which uniqueness is applied already exist.

The fixed-length maximum is classical (see \cite[Theorem~1.5]{KSS}). We include the signed-area equality case for nonsimple chains and the strict upper-box assertion needed below. For a closed chain of vectors $e_1,\ldots,e_n\in\R^2$ with $\sum e_i=0$, define
\[
 S(e)=\frac12\sum_{j<i}e_j\times e_i,
\]
where $x\times y$ is the planar determinant. This is its oriented area, with multiplicity if necessary.

\begin{lemma}[Area maximum for closed chains]\label{lem:max}
Let $P$ be the convex cyclic polygon with positive side lengths $a_i$ and area $K$. For any closed chain with these lengths, in any order, $|S|\leq K$. Equality holds only for a convex cyclic polygon traversed once, in one of the two orientations. If the centre of $P$ is inside or on its boundary, the same upper bound holds for lengths $0<b_i\leq a_i$ (up to permutation), and it is strict if at least one $b_i<a_i$.
\end{lemma}
\begin{proof}
For each permutation $\sigma$ of $\{1,\ldots,n\}$, consider the set
\[
 \mathcal C_\sigma=\{(e_1,\ldots,e_n)\in(\R^2)^n:
 \textstyle\sum_i e_i=0,\ b_{\sigma(i)}\leq |e_i|\leq a_{\sigma(i)}\}.
\]
The admissible set is the finite union of these compact sets. For the fixed-length assertion take $b_i=a_i$. The union contains $P$, so the maximal signed area is positive. Reversing traversal (reversing the order and negating all the edge vectors) preserves admissibility and changes the sign of the area. It therefore suffices to maximize $S$.

At a maximum every three vertices encountered in cyclic traversal order form a nonnegative oriented triangle. Indeed, cyclically relabel the edges to start at the first selected vertex and split the chain at the three vertices into successive blocks with displacements $v_1,v_2,v_3$, so $v_1+v_2+v_3=0$. The area contribution between different blocks is $\tfrac12(v_1\times v_2+v_1\times v_3+v_2\times v_3)$. Exchanging the first two blocks moves their edge vectors and their length-bound labels together, so the new chain belongs to the same admissible union. The within-block contributions are unchanged, and the area changes by $-v_1\times v_2$. This is strictly positive if the selected triangle is negatively oriented.

In particular, all vertices lie in the closed left half-plane of each directed edge (apply the triple condition starting with that edge). Since the area is positive, the convex hull has interior. Each nonzero edge therefore lies on its boundary, oriented counterclockwise. A hull vertex cannot lie in the relative interior of a traversed edge. If the traversal made at least two circuits, choose three distinct hull vertices $A,B,C$ in counterclockwise order. Encounter $A,C$ on one circuit and $B$ on the next; the triple $(A,C,B)$ is negatively oriented, a contradiction. Thus the chain traverses the weakly convex boundary exactly once.

We now show it is cyclic, without assuming that a weakly convex maximum is strictly convex. Let $p_i=\sum_{j<i}e_j$ and $m_i=p_i+e_i/2$. Denote counterclockwise rotation through $\pi/2$ by $J$. At a closed chain, $\nabla_{e_i}S=\tfrac12J(\sum_{j<i}e_j-\sum_{j>i}e_j)=Jm_i$. Vary the angles of the $e_i$ with their lengths fixed. The derivative of the closure constraint has columns $Je_i$ and has rank two: otherwise all edges would be parallel and the area zero. Hence the Lagrange multiplier rule yields $\lambda\in\R^2$ such that
\[
 (Jm_i-\lambda)\cdot Je_i=0\quad\text{for all }i.
\]
With $O=-J\lambda$, this is $(m_i-O)\cdot e_i=0$, or $|p_i-O|^2=|p_i+e_i-O|^2$. Thus all vertices are on one circle. Combined with the once-traversed convex boundary this gives a strictly convex cyclic polygon: three distinct consecutive collinear points cannot lie on a circle, and no positive-length edge repeats a vertex on a single circuit. The uniqueness of the convex cyclic polygon for a given ordered length list is classical \cite{Pinelis,KSS}. For completeness, the preceding half-angle argument includes the exterior-centre case. Its area is invariant under permuting lengths, because one may permute the half-central angles in \eqref{eq:angles}, preserving their sum and radial area sum. For the fixed-length problem this gives maximum $K$ and the stated equality case.

For the box assertion, suppose that a maximizing length $c_j<a_j$ (with the lengths relabelled to match their bounds). Write $e_i=c_i(\cos\psi_i,\sin\psi_i)$. Since two columns of the angular closure derivative are independent, fix the other angles and lengths and solve the two closure equations locally for those two angles as smooth functions of $c_j$ by the implicit function theorem. This gives a feasible one-sided variation increasing $c_j$ while all other lengths remain fixed; the bound $c_j<a_j$ allows a sufficiently small positive increase. The angle corrections contribute zero to the derivative of $S-\lambda\cdot\sum_i e_i$ by the stationary equations, and the total closure derivative is zero. Therefore the derivative of area along such a feasible variation, per unit increase in $c_j$, is
\begin{equation}\label{eq:derivative}
 (Jm_j-\lambda)\cdot e_j/c_j=\frac{D_c}{2}\cos\vartheta_j,
\end{equation}
where $D_c$ and $\vartheta_j$ are the diameter and half-central angle of the maximizing cyclic polygon. The identity follows by writing the midpoint relative to $O$ as $D_c\cos\vartheta_j/2$ times the radial unit vector at the middle of the arc; the edge direction is its $J$-rotation. At a maximum the derivative is nonpositive, so $\vartheta_j\geq\pi/2$. There is at most one such index, and consequently all other $c_i=a_i$.

Set $h=\pi-\vartheta_j\leq\pi/2$. Since the other angles sum to $h$, they are in $(0,h)$, and $c_j$ is the longest edge. The function $f(x)=\arcsin(\sin x/\sin h)$ is convex on $[0,h]$: for $h<\pi/2$, its second derivative on $(0,h)$ is
\[
 \frac{\sin x\cos^2 h}{(\sin^2h-\sin^2x)^{3/2}}\geq0,
\]
and for $h=\pi/2$ it is the identity. Hence $f(x)\leq (\pi/2)x/h$ and
\[
 \sum_{i\ne j}\arcsin(c_i/c_j)\leq\pi/2.
\]
Using $a_i=c_i$ for $i\ne j$ and $a_j>c_j$, we obtain $\sum_{i\ne j}\arcsin(a_i/a_j)<\pi/2$. But if the original polygon has every $\theta_i\leq\pi/2$, its longest edge is $a_j$ and $D\geq a_j$. Then
\[
 \sum_{i\ne j}\arcsin(a_i/a_j)\geq\sum_{i\ne j}\theta_i=\pi-\theta_j\geq\pi/2,
\]
a contradiction. Thus every maximum in the box has $c_i=a_i$. Its area is $K$, and a chain with a strictly smaller edge cannot attain it.
\end{proof}

\begin{lemma}[Exterior-centre obstruction]\label{lem:outside}
If the centre is exterior to $P$, then its longest edge, say $a_j$, satisfies $a_j^2>\sum_{i\ne j}a_i^2$.
\end{lemma}
\begin{proof}
The unique angle $\theta_j>\pi/2$ has $h=\pi-\theta_j=\sum_{i\ne j}\theta_i<\pi/2$ and $a_j=D\sin h$ is the longest edge. Iterating $\sin^2(x+y)-\sin^2x-\sin^2y=2\sin x\sin y\cos(x+y)>0$ for positive summands with sum at most $h$ proves the claim.
\end{proof}

\section{Rigidity of the complex fibre}\label{sec:complex}
For any list $V=(V_i)$ define the polynomial
\begin{equation}\label{eq:C}
 C_a(V)=\frac{\prod_i(V_i+\ii a_i)-\prod_i(V_i-\ii a_i)}{2\ii}.
\end{equation}
This is a polynomial with real coefficients; the notation does not mean taking the imaginary part of a complex variable. Put $q=16K^2$. Consider the system
\begin{equation}\label{eq:system}
 U_i^2+a_i^2=T\ (1\leq i\leq n),\quad C_a(U)=0,\quad \left(\sum_i a_iU_i\right)^2=q.
\end{equation}
\begin{theorem}[Complex-fibre rigidity]\label{thm:fibre}
For the side lengths and area of a convex cyclic polygon, the complex solutions of \eqref{eq:system} are precisely $(t,u)$ and $(t,-u)$. Both are reduced points. The same statement holds for the squared-side system
\begin{equation}\label{eq:Wsystem}
 W_i^2=s_i(T-s_i),\quad C_s(W)=0,\quad \left(\sum_i W_i\right)^2=q,
\end{equation}
where $C_s$ is defined as in \eqref{eq:C} with the $a_i$ replaced by $s_i$; its solutions are $(t,\pm w)$.
\end{theorem}
\begin{proof}
The $W$ system is obtained from the $U$ system by $W_i=a_iU_i$ since $C_s(W)=(\prod_i a_i)C_a(U)$. It suffices to study the latter. Let $(T,U)$ be a complex solution and set $Z=\sum_i a_iU_i=\pm4K\ne0$. A nonpositive real $T$ makes every $U_i$ purely imaginary, contrary to $Z$ being nonzero real. Thus $T$ is either positive real or nonreal. Since the defining polynomials have real coefficients, conjugating a solution gives another solution with the same real $Z$. It suffices to consider $\Ima T\geq0$; if a conjugated solution is real then so is the original. As $T\notin(-\infty,0]$, choose its square root with positive real part and write
\[
 \sqrt T=\rho e^{\ii\varphi},\qquad \rho=\sqrt{|T|}>0,\quad 0\leq\varphi<\pi/2.
\]

\emph{Complex angles.} We may write, for each $i$,
\begin{equation}\label{eq:eta}
 a_i=\sqrt T\sin\eta_i,\quad U_i=\varepsilon_i\sqrt T\cos\eta_i,\quad
 \eta_i=\alpha_i-\ii\beta_i,\quad 0<\alpha_i\leq\pi/2,\quad\beta_i\geq0,
\end{equation}
with $\varepsilon_i=\pm1$. To see existence for $\varphi>0$, write $a_i/\sqrt T=x-\ii y$, $x,y>0$. There is a unique $r>0$ satisfying $x^2/(1+r)+y^2/r=1$, since the left-hand side decreases strictly from $+\infty$ to $0$. Take $\sinh^2\beta_i=r$ and $\sin\alpha_i=x/\sqrt{1+r}$, $\cos\alpha_i=y/\sqrt r$. For $\varphi=0$ and $a_i\leq\rho$, take $\beta_i=0$ and $\alpha_i=\arcsin(a_i/\rho)$. Otherwise take $\alpha_i=\pi/2$ and $\cosh\beta_i=a_i/\rho$. In each case the sine identity holds, and the signs follow from $U_i^2=T-a_i^2$ (either sign is immaterial when $U_i=0$).

Write $P_\pm=\prod_i(U_i\pm\ii a_i)$. Closure gives $P_+=P_-$, while $P_+P_-=T^n$, so $P_+^2=T^n$. For each $i$, $U_i+\ii a_i=\varepsilon_i\sqrt T\exp(\ii\varepsilon_i\eta_i)$. Consequently $P_+^2/T^n=\exp(2\ii\sum_i\varepsilon_i\eta_i)=1$. Taking modulus and argument separately yields
\begin{equation}\label{eq:mom1}
 \sum_i\varepsilon_i\beta_i=0,\qquad \sum_i\varepsilon_i\alpha_i\in\pi\mathbb Z.
\end{equation}
Because $a_i$ is real, one can conjugate its expression in \eqref{eq:eta} before multiplying by $U_i$. This is the essential identity:
\begin{align}
 a_iU_i&=\varepsilon_i\rho^2\sin(\alpha_i+\ii\beta_i)\cos(\alpha_i-\ii\beta_i)\notag\\
 &=\frac{\varepsilon_i\rho^2}{2}(\sin 2\alpha_i+\ii\sinh 2\beta_i).
 \label{eq:areaid}
\end{align}
In particular $\Ima Z=0$ implies
\begin{equation}\label{eq:mom2}
 \sum_i\varepsilon_i\sinh 2\beta_i=0.
\end{equation}
Also, taking the absolute square of $a_i=\sqrt T\sin\eta_i$ gives
\begin{equation}\label{eq:short}
 a_i^2=\rho^2(\sin^2\alpha_i+\sinh^2\beta_i).
\end{equation}

\emph{The hyperbolic moment obstruction.} Suppose at least one $\beta_i>0$. We first prove that the original polygon cannot have exterior centre. Put $g(x)=\sinh(2x)-2x$. Equations \eqref{eq:mom1} and \eqref{eq:mom2} imply $\sum_i\varepsilon_i g(\beta_i)=0$. For $\beta_i>0$, the imaginary part of $e^{\ii\varphi}\sin(\alpha_i-\ii\beta_i)$ vanishes. Thus
\[
 \sin\varphi\sin\alpha_i\cosh\beta_i
 =\cos\varphi\cos\alpha_i\sinh\beta_i.
\]
Squaring and using $\cos^2\alpha_i=1-\sin^2\alpha_i$ gives $\sin^2\alpha_i=\cos^2\varphi\sinh^2\beta_i/(\sin^2\varphi+\sinh^2\beta_i)$. The denominator is positive also when $\varphi=0$. Therefore
\begin{equation}\label{eq:a-beta}
 a_i^2=\rho^2\frac{\sinh^2\beta_i\cosh^2\beta_i}{\sin^2\varphi+\sinh^2\beta_i}.
\end{equation}
For fixed $\rho,\varphi$, this expression is strictly increasing in positive $\beta_i$: writing $r=\sinh^2\beta_i$ and $b=\sin^2\varphi$, the derivative of $r(1+r)/(r+b)$ is $(r^2+2br+b)/(r+b)^2>0$. If $\varphi>0$ then no $\beta_i$ is zero, since $a_i/\sqrt T$ is nonreal. When $\varphi=0$, the indices with $\beta_i=0$ have $a_i\leq\rho$, less than any with $\beta_i>0$. Furthermore
\begin{equation}\label{eq:ratio}
 \frac{g(\beta_i)}{a_i^2}=\rho^{-2}\left(\cos^2\varphi\,\frac{g(\beta_i)}{\cosh^2\beta_i}+\sin^2\varphi\,\frac{g(\beta_i)}{\sinh^2\beta_i}\right).
\end{equation}
The two functions of a positive argument on the right are strictly increasing, since their derivatives are respectively $4x\tanh x\operatorname{sech}^2x$ and $4\operatorname{csch}^2x(x\coth x-1)$. The latter is positive because $\tanh x<x$. Indices with $\beta_i=0$ have ratio zero. Choose a longest edge $a_j$; then $\beta_j>0$ and $g(\beta_j)>0$. The moment equality and monotonicity give
\[
 g(\beta_j)\leq\sum_{i\ne j}g(\beta_i)\leq\frac{g(\beta_j)}{a_j^2}\sum_{i\ne j}a_i^2.
\]
In fact the inequality $a_j^2\leq\sum_{i\ne j}a_i^2$ is strict. If at least one $\beta_i<\beta_j$ for $i\ne j$, the corresponding ratio in the second inequality is strictly smaller (also when $\beta_i=0$, since $a_i>0$). If all $\beta_i=\beta_j$, all the $a_i$ are equal by \eqref{eq:a-beta}, and strictness follows from $n\ge3$. Hence
\begin{equation}\label{eq:strictmoment}
 a_j^2<\sum_{i\ne j}a_i^2.
\end{equation}
This contradicts Lemma~\ref{lem:outside} if the original centre is exterior. The original centre is consequently interior or on the boundary.

\emph{Projection to a real closed chain.} On a real circle of radius $\rho/2$, start at an arbitrary point and use successive directed central angles $2\varepsilon_i\alpha_i$. By \eqref{eq:mom1} the chain closes. Its lengths $b_i=\rho\sin\alpha_i$ satisfy $0<b_i\leq a_i$ by \eqref{eq:short}, with at least one strict inequality. Its signed area, by \eqref{eq:areaid}, is
\[
 S=\frac{\rho^2}{8}\sum_i\varepsilon_i\sin 2\alpha_i=\frac14\Rea Z=\pm K.
\]
This contradicts the strict box assertion in Lemma~\ref{lem:max}. Hence all $\beta_i=0$. Since $a_i=\sqrt T\sin\alpha_i$ with $\sin\alpha_i>0$, the chosen square root is positive real; therefore $T>0$ and every $U_i$ is real. The case of positive $T$ with some purely imaginary $U_i$ has also been excluded.

\emph{Real equality case.} Choose $\theta_i'\in(0,\pi)$ with $a_i=\sqrt T\sin\theta_i'$ and $U_i=\sqrt T\cos\theta_i'$. Closure gives $\sum_i\theta_i'\in\pi\mathbb Z$. Starting at any point of the circle of diameter $\sqrt T$, use successive central increments $2\theta_i'$ modulo $2\pi$. The resulting chain has lengths $a_i$ and signed area $Z/4=\pm K$. By Lemma~\ref{lem:max}, it is a convex cyclic polygon, traversed once in either orientation. By uniqueness for the ordered length list, $T=t$. For positive traversal the counterclockwise half-angles are $\theta_i'=\theta_i$; for negative traversal their clockwise magnitudes are $\pi-\theta_i'=\theta_i$, by uniqueness applied after reflection. Hence in the first case $U_i=u_i$ for every $i$, and in the second $U_i=-u_i$ for every $i$, including a possible diameter edge. Conversely both points satisfy \eqref{eq:system} by \eqref{eq:radial}.

\emph{Reducedness.} At $(t,u)$ let $P_0=\prod_i(u_i+\ii a_i)=-D^n$. Linearizing the first $n+1$ equations of \eqref{eq:system} gives
\begin{equation}\label{eq:linear}
 2u_i\,dU_i=dT,\qquad dC_a=-\frac{P_0}{t}\sum_i a_i\,dU_i=0.
\end{equation}
If every $u_i\ne0$, then $\sum_i\tan\theta_i\ne0$: the sum is positive when all angles are acute; if one is obtuse, the tangent of the sum of the remaining positive angles (which is less than $\pi/2$) is strictly greater than their tangent sum, so the full sum is negative. Substitution of $dU_i=dT/(2u_i)$ into the closure differential gives $dT\sum_i\tan\theta_i=0$. Hence $dT=0$ and all $dU_i=0$. If one $u_j=0$, then $dT=0$ immediately, all other $dU_i=0$, and the closure differential forces $dU_j=0$. The two points are interchanged by the simultaneous sign change of the $U_i$, so the same full-rank Jacobian holds at the other point. The first $n+1$ equations already have an invertible $(n+1)\times(n+1)$ Jacobian at each point. The full fibre is zero-dimensional because it has exactly these two complex points. In its Artinian local ring at either point, the vanishing tangent space says $\mathfrak m/\mathfrak m^2=0$; Nakayama's lemma gives $\mathfrak m=0$. Both local rings are therefore $\C$, proving reducedness and both assertions.
\end{proof}

\begin{corollary}[Real spectral dominance and a complex strip]\label{cor:spectrum}
Keep the side lengths fixed and retain only the radial and closure equations $U_i^2+a_i^2=T$, $C_a(U)=0$. Let $Z=\sum_i a_i U_i$ at any complex solution. If $Z^2\in\R$, then $Z^2\leq16K^2$, with equality only at $(t,\pm u)$. Moreover, if the original polygon has interior or boundary circumcentre, every complex solution satisfies $|\Rea Z|\leq4K$, with equality only at those same two points.
\end{corollary}
\begin{proof}
If $Z^2\leq0$, the first inequality is immediate. Otherwise $Z$ is nonzero real, so the analysis leading to \eqref{eq:mom1}--\eqref{eq:ratio} applies without imposing $Z^2=q$: its only area hypothesis was $\Ima Z=0$. If some $\beta_i>0$, the moment obstruction puts the original centre inside or on its boundary, and the projected closed chain has $S=Z/4$. The strict box inequality then yields $|Z|<4K$. When all $\beta_i=0$, the fixed-length signed-area bound applies directly, with equality exactly at the two geometric points. This proves the first assertion. For the second, if $T$ is nonpositive real then $\Rea Z=0$. In every other case the projection of \eqref{eq:eta} is defined using the closure relation alone and has $S=\Rea Z/4$. When the original centre is already known to be inside or on the boundary, the box inequality applies without any moment condition on $\Ima Z$. At least one nonzero $\beta_i$ gives strict inequality; otherwise the real equality case of Lemma~\ref{lem:max} applies.
\end{proof}
\begin{remark}
The strict moment inequality \eqref{eq:strictmoment} gives a further conclusion independent of maximality: for any positive side data satisfying $2\max_i a_i^2\ge\sum_i a_i^2$, every solution of the radial and closure equations with $Z\in\R\setminus\{0\}$ has $T>0$ and all $U_i\in\R$. Indeed the complex-angle construction and moment argument use only the nonzero real value of $Z$; any positive $\beta_i$ would contradict the prescribed inequality. The spectral statement concerns the actual radial and closure equations. It does not assert that every root of an arbitrary unsaturated eliminant, or of an eliminant after an exceptional specialization, is realized by that system. 
\end{remark}

\section{Exact elimination and descent}\label{sec:elim}
The complex theorem is stronger than an assertion about conjugate roots of a particular Heron polynomial. It gives the full specialized ideal, including at diameter edges and repeated side lengths.
\begin{theorem}[Coordinate algebra and reduced Gr\"obner basis]\label{thm:gb}
Let $L\subseteq\R$ be a subfield containing all $s_i$ and $K^2$, and define the ideal in $L[T,W_1,\ldots,W_n,Z]$
\[
 I=\langle W_i^2-s_i(T-s_i),\ C_s(W),\ Z-\textstyle\sum_iW_i,\ Z^2-q\rangle,
\]
with $q=16K^2$. Then $t\in L$ and $r_i=w_i/(4K)\in L$, and
\begin{equation}\label{eq:gb}
 I=\langle T-t,\ W_1-r_1Z,\ldots,W_n-r_nZ,\ Z^2-q\rangle.
\end{equation}
The generators on the right are the reduced Gr\"obner basis for the lexicographic order $T>W_1>\cdots>W_n>Z$. In particular, the coordinate algebra is $L[Z]/(Z^2-q)$, of dimension two over $L$. If $4K\in L$ and we impose $Z=4K$, the resulting algebra is $L$.
\end{theorem}
\begin{proof}
After extension of scalars to $\C$, Theorem~\ref{thm:fibre} gives the two reduced points $(t,w,4K)$ and $(t,-w,-4K)$. Since extension of scalars preserves dimension, the quotient algebra has dimension two over $L$. The images of $1,Z$ are independent by evaluation at these points and hence form a basis. The image of $T$ has the same value at both points, so it equals its constant coefficient $t\in L$; each $W_i$ has opposite values at the two points, so it equals $r_i Z$, with $r_i\in L$. These relations generate the ideal: the proposed quotient has dimension two and surjects onto the original quotient. The leading monomials of the proposed generators are pairwise relatively prime and no nonleading monomial is divisible by any of them, so the basis is reduced for the given order.
\end{proof}
\begin{corollary}[Unsquared parameters]\label{cor:galois}
If the real subfield $L$ contains the side lengths, then $t\in L(K^2)$ and $u_i/K\in L(K^2)$. In particular $u_i\in L(K)$.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:gb} over $L(K^2)$ and divide $w_i$ by $a_i$.
\end{proof}

The descent needed for the main arithmetic conclusion can also be proved without the Jacobian calculation or Gr\"obner bases.
\begin{proposition}[Field descent from the set-theoretic fibre]\label{prop:descent}
Let $B\subseteq\R$ be a subfield containing all $s_i$ and $q=16K^2$. Then $t\in B$ and $w_i/(4K)\in B$ for all $i$. Only the set-theoretic assertion of Theorem~\ref{thm:fibre} is needed.
\end{proposition}
\begin{proof}
Put $Z_0=4K$ and let
\[
 E=B(t,w_1/Z_0,\ldots,w_n/Z_0)\subseteq\C.
\]
Every $B$-embedding $E\hookrightarrow\C$ extends to an embedding $E(Z_0)\hookrightarrow\C$, because $Z_0$ is algebraic over $B$. The images of $(t,w,Z_0)$ satisfy the squared-side equations and $Z_0^2=q$, so Theorem~\ref{thm:fibre} forces the image to be either $(t,w,Z_0)$ or $(t,-w,-Z_0)$. In both cases $t$ and each $w_i/Z_0$ are fixed. Thus there is only one embedding of $E$ into $\C$ over $B$. For a finitely generated extension of characteristic zero this implies $E=B$: if the transcendence degree were positive, translate one member of a transcendence basis by $1$ and extend the resulting embedding through the algebraic extension; if the extension were algebraic of degree greater than one, separability would give more than one embedding. This proves $t,w_i/Z_0\in B$ directly.
\end{proof}
In particular, the rational decomposability argument does not require schemes, Gr\"obner bases, or generic elimination.

\section{Distance fields, coordinates and square classes}\label{sec:distance}
We now prove Theorem~\ref{thm:main} and Corollary~\ref{cor:odd}. Take $B=L(K^2)$. By Proposition~\ref{prop:descent} (or Theorem~\ref{thm:gb}), $t\in B$ and $w_i/K\in B$.
\begin{proof}[Proof of Theorem~\ref{thm:main}]
On the unit circle, after putting the first vertex at $1$, each successive vertex is obtained by multiplying by
\begin{equation}\label{eq:rotation}
 q_i=e^{2\ii\theta_i}=\frac{t-2s_i+2\ii w_i}{t}.
\end{equation}
Each $q_i$ lies in the two-dimensional $B$-algebra $B+\ii K B$ (within $\C$). Hence any product of consecutive factors has real part in $B$ and imaginary part in $KB$. In particular,
\begin{equation}\label{eq:distance}
 d_{ij}^2=\frac{t}{2}\left(1-\Rea\prod_{\ell=i}^{j-1}q_\ell\right)\in B.
\end{equation}
For a closed chain of original vertices, each directed displacement rotation on the unit circle is a product of consecutive $q_i$ or its inverse. Its signed area is $t/8$ times the sum of the imaginary parts of these rotations, and hence lies in $KB$. This proves one field inclusion and the area-ratio assertion.

Conversely, let $E=L(d_{ij}^2:i<j)$. With one vertex as origin, choose two independent vertex vectors $v,w$. Their Gram matrix, and all inner products between vertex vectors, lie in $E$ by polarization of squared distances. Every vertex is an $E$-linear combination of $v,w$, by inversion of the nonsingular Gram matrix. The polygon area is $K=c\det(v,w)$ with $c\in E$ by the shoelace formula. Since $\det(v,w)^2=|v|^2|w|^2-(v\cdot w)^2\in E$, we obtain $K^2\in E$. Hence $B=E$.

For each triple of distinct vertices its positive triangle area $A$ belongs to $KB^\times$ and satisfies $A=d_{ij}d_{jk}d_{ik}/(4R)$. Therefore
\begin{equation}\label{eq:triple}
 [d_{ij}^2][d_{jk}^2][d_{ik}^2]=[4R^2K^2]=\delta
\end{equation}
in the square-class group (the factor $4$ is a square). Iterating this identity along a path of boundary edges yields the first equation of \eqref{eq:class}. Taking the path from vertex $1$ to vertex $n$ and using $d_{1n}=a_n$ yields the second equation, since the group has exponent two. This finishes the proof.
\end{proof}
\begin{proof}[Proof of Corollary~\ref{cor:odd}]
Here $B=L$ and each $[s_i]=1$. In odd order, \eqref{eq:class} forces $\delta=1$, so $2RK\in L$, hence $R/K=2RK/(2K^2)\in L$, and every $d_{ij}\in L$. Here we use that the positive square root of a nonzero square in a real subfield also belongs to that subfield. In even order, the class of a chord square is $\delta^{j-i-1}$, so its positive length belongs to $L$ for odd span and to $(K/R)L$ for even span; a span-two chord exists. If $K\in L$, every radial wedge has signed area $w_i/4\in L$; when $R\in L$ its sides are in $L$ as well. Conversely, radial decomposability requires the lengths of the radial sides, namely $R$, to be in $L$. Thus radial decomposability is equivalent to $R\in L$. This holds in odd order since $R/K\in L$. If $R\notin L$, then $n$ is even and $K/R\notin L$. Every even-span chord has nonzero length in $(K/R)L$ and therefore has length outside $L$. To obtain the required quadrilateral decomposition, use the chords from vertex $1$ to vertices $4,6,\ldots,n-2$ to partition the polygon into $n/2-1$ quadrilaterals (for $n=4$ no cuts). All cut lengths have odd span and are in $L$; all quadrilateral areas belong to $KL=L$. This is exactly the desired decomposition. For $L=\Q$ this proves both decomposability assertions of \cite{BM}.
\end{proof}
\begin{corollary}[Full distance field]\label{cor:full}
Let $B=L(K^2)$ as above. Then
\[
 B(d_{ij}:i<j)=\begin{cases}
 B(a_1,\ldots,a_n),&n\text{ odd},\\
 B(a_1,\ldots,a_n,2RK),&n\text{ even}.
 \end{cases}
\]
If all $a_i\in L$ and $n$ is odd, $L(d_{ij}:i<j)=L(K^2)$. If all $a_i\in L$ and $n$ is even, $L(d_{ij}:i<j)=B(2RK)$, with degree at most two over $B$.
\end{corollary}
\begin{proof}
By \eqref{eq:class}, every $d_{ij}$ belongs to $B(a_1,\ldots,a_n,2RK)$. In odd order $[4R^2K^2]=\prod_i[s_i]$, so $4R^2K^2/\prod_i s_i$ is a square in $B^\times$. Taking positive square roots gives $2RK/\prod_i a_i\in B$, hence $2RK\in B(a_1,\ldots,a_n)$. In even order, for three consecutive vertices with triangle area $A>0$, we have $A/K\in B^\times$ and $d_{12}d_{23}d_{13}=4RA$, so $2RK=d_{12}d_{23}d_{13}/(2A/K)\in B(d_{ij}:i<j)$. The side lengths themselves are among the vertex distances. These observations prove the reverse inclusions. The last assertions follow from Theorem~\ref{thm:main}, which already puts $B$ in the field of distances.
\end{proof}
\begin{corollary}[Planar realization]\label{cor:coords}
There is a normalized realization of the vertices on the unit circle of the form $(x_i,Ky_i)$ with $x_i,y_i\in B$. If $a_1\in B$, a congruent realization of the original polygon with first edge on the horizontal axis has coordinates in $B\times KB$. In particular every rational-sided cyclic polygon of rational area has a realization with rational Cartesian coordinates, including the even-order polygons with irrational circumradius.
\end{corollary}
\begin{proof}
The normalized assertion is immediate from \eqref{eq:rotation}. For the original polygon put its first two vertices at $(0,0)$ and $(a_1,0)$. Then the $x$ coordinate of vertex $i$ is $(a_1^2+d_{1i}^2-d_{2i}^2)/(2a_1)\in B$, while the signed $y$ coordinate is twice the oriented triangle area of $(1,2,i)$ divided by $a_1$, hence is in $KB$. The last assertion is the special case $B=\Q$, $K\in\Q$.
\end{proof}

\section{The area field over the radius field}\label{sec:extension}
We now use square-class separation over the real field $F=L(t)$. This is related to the splitting theorem for rational geodetic angles of Conway, Radin and Sadun \cite[Theorem~3]{CRS}. Convexity will force at most two classes and give an exact relative degree.
\begin{theorem}[Radius and area fields]\label{thm:degree}
Under the assumptions of Theorem~\ref{thm:main}, put $F=L(4R^2)$. The nonzero numbers $a_i^2(4R^2-a_i^2)$ occupy at most two square classes in $F$. If there is one class then $B=F$; if there are two classes then $[B:F]=2$. In the latter case the edges in each class have half-central angles summing to $\pi/2$. Both degrees occur.
\end{theorem}
\begin{proof}
Write $F=L(t)$, $E=F(w_i:i)$ and $G=\operatorname{Gal}(E/F)$. This is a multiquadratic Galois group, since $w_i^2=s_i(t-s_i)\in F$. For each nonzero $w_i$ let $\chi_i\colon G\to\{\pm1\}$ denote its sign character. Two nonzero $w_i$ have equal characters precisely when their squares have the same square class. Closure holds in $E(\ii)$; as $E\subseteq\R$, each automorphism of $E/F$ extends fixing $\ii$. For $\sigma\in G$, the subset $J_\sigma$ of flipped nonzero parameters satisfies
\begin{equation}\label{eq:flips}
 \sum_{i\in J_\sigma}\theta_i\in(\pi/2)\mathbb Z,
\end{equation}
by comparing $\prod_i(w_i+\ii s_i)^2=t^n\prod_i s_i$ before and after $\sigma$. The ratio of a flipped unsquared factor to the original one is $-e^{-2\ii\theta_i}$, so the ratio of the squared products is $\exp(-4\ii\sum_{i\in J_\sigma}\theta_i)=1$. If some $w_j=0$, then $\theta_j=\pi/2$ and the sum of other angles is $\pi/2$. Every nontrivial automorphism must flip all nonzero parameters by \eqref{eq:flips}; consequently they share one class. Their sum $4K$ lies in the corresponding one-dimensional square-root space over $F$, so $K^2\in F$. Theorem~\ref{thm:main} then gives $B=F$, settling the diameter-edge case.

Assume now all $w_i\ne0$. For $\chi\in\widehat G$ let $M_\chi=\sum_{\chi_i=\chi}\theta_i$. Its finite Fourier transform is
\[
 \widehat M(\sigma)=\sum_\chi M_\chi\chi(\sigma)=\pi-2\sum_{i\in J_\sigma}\theta_i.
\]
At the identity it is $\pi$. For a nonidentity automorphism with a proper flipped set it is zero by \eqref{eq:flips}. There is at most one element $\sigma_0$ flipping all parameters (the $w_i$ generate $E$), in which case $\widehat M(\sigma_0)=-\pi$. By Fourier inversion, if no such element exists then every character has weight $\pi/|G|$; if it exists then $M_\chi=\pi(1-\chi(\sigma_0))/|G|$. In either case the $m$ actually occurring classes all have weight $\Theta=\pi/m$.

Suppose $m\geq3$. Pick any occurring class $\gamma\in F^\times/(F^\times)^2$, represented by a positive element $c$, and let $J$ be its index set, of cardinality $k$. Then $w_i\in\sqrt c F$ for $i\in J$, and
\[
 \prod_{i\in J}(w_i+\ii s_i)=\left(D^k\prod_{i\in J}a_i\right)(\cos\Theta+\ii\sin\Theta).
\]
For even $k$ its real part belongs to $F$ and its imaginary part to $\sqrt c F$; for odd $k$ the roles are exchanged. Both are nonzero since $0<\Theta<\pi/2$. Their ratio squared therefore shows that the square class of $\tan^2\Theta$ equals $\gamma$ (inversion does not change a square class). As $\Theta$ is common to all classes, they must coincide, a contradiction. Thus $m\leq2$.

If $m=1$, then $4K=\sum_i w_i$ lies in a single $\sqrt c F$, so $K^2\in F$. If $m=2$, each group has angle sum $\pi/2$, so every nonzero member has positive $w_i$. Consequently
\[
 4K=A\sqrt{c_1}+B_0\sqrt{c_2},\qquad A,B_0\in F_{>0},\qquad [c_1]\ne[c_2].
\]
Squaring gives $F(K^2)=F(\sqrt{c_1c_2})$, a quadratic extension. Theorem~\ref{thm:main} gives $F\subseteq L(K^2)$, so in both cases $L(K^2)=F(K^2)$ as claimed.
\end{proof}
\begin{example}[Sharpness]\label{ex:sharp}
For $D=1$ take the ordered five lengths $(3/5,4/5,1/2,1/2,1/2)$. Their half-central angles sum to $\pi$: the first two are complementary and the remaining three equal $\pi/6$. The radial parameters $u_i$ are $(4/5,3/5,\sqrt3/2,\sqrt3/2,\sqrt3/2)$, so $4K=24/25+3\sqrt3/4$. Thus $\Q(R^2)=\Q$ and $\Q(K^2)=\Q(\sqrt3)$. The squared-side radial classes are represented by $1$ and $3$. Degree one occurs, for example, for the unit square or a $3,4,5$ triangle.
\end{example}

\section{Rational dissections and complete parametrizations}\label{sec:classification}
The square-class formula determines all rational chords when the sides and area are rational. We use it first to classify dissections, then to prove completeness of the Gaussian-rational construction.
\begin{corollary}[All rational dissections]\label{cor:dissection}
Suppose all side lengths and the area $K$ belong to a real subfield $L$. If $R\in L$, every subpolygon on at least three original vertices, in their circular order, has all its sides and area in $L$. If $R\notin L$, then $n$ is even, and such a subpolygon has all its sides in $L$ if and only if its vertex indices alternate between odd and even, including across the closing edge. Its area belongs to $L$ in either case. In particular, every subpolygon with sides in $L$ in the second case has even order, and no triangulation using only the original vertices has all its edges in $L$.

In the case $R\notin L$, a dissection along noncrossing chords of the original polygon has every piece with sides and area in $L$ if and only if every cutting chord has endpoints of opposite parity. Every such dissection can be refined into a dissection into $n/2-1$ convex cyclic quadrilaterals over $L$, none radially decomposable over $L$.
\end{corollary}
\begin{proof}
The area assertion is Theorem~\ref{thm:main}, and Corollary~\ref{cor:odd} gives rationality of every chord when $R\in L$. Otherwise $K/R\notin L$ and the odd-span chords are precisely those in $L$: a positive even-span chord lies in $(K/R)L$ and cannot lie in $L$. For even $n$ this is exactly the opposite-parity condition, independently of which boundary arc is used. Applying it to the successive sides of a subpolygon proves the criterion, and alternating parity on a cyclic list requires even order. Every cutting chord is a side of the resulting pieces, so the same criterion applies to dissections. In each even alternating subpolygon, the fan of quadrilaterals obtained by drawing the chords from its first vertex to its fourth, sixth, and subsequent even-numbered vertices up to the penultimate even vertex uses only opposite-parity endpoints. This refines the dissection. If there are $q$ quadrilaterals in the refinement, counting edges (each interior cut occurs twice, and there are $q-1$ cuts) gives $4q=n+2(q-1)$, so $q=n/2-1$. Each quadrilateral shares the original circumcircle and thus its radius is not in $L$; radial decomposability would require both radii of each nondegenerate radial wedge in $L$.
\end{proof}

\begin{corollary}[Completeness of the generalized Eulerian parametrization]\label{cor:eulercomplete}
Fix $n\ge3$. For odd $n$ put $c=1$; for even $n$ allow $c$ to be any positive squarefree integer having no prime divisor congruent to $3\pmod4$. Choose $H\in\Q(\ii)$ of norm $H\overline H=c$ and choose $n-1$ Gaussian rationals $h_j$ of norm $c$ by
\[
 h_j=H\frac{1+\ii x_j}{1-\ii x_j},\qquad x_j\in\Q\cup\{\infty\},\quad j<n,
 \qquad h_n=-\frac{c^{n/2}}{\prod_{j<n}h_j},
\]
where the quotient at $\infty$ is $-1$. In odd order $c^{n/2}=1$. Retain the parameters for which $\theta_j=\arg h_j\in(0,\pi)$ for all $j$ and $\sum_j\theta_j=\pi$. For any $\lambda\in\Q_{>0}$ set
\[
 a_j=\lambda\Ima h_j,\qquad R=\frac{\lambda\sqrt c}{2},\qquad
 K=\frac{\lambda^2}{4}\sum_j(\Rea h_j)(\Ima h_j).
\]
These formulas give exactly all nondegenerate convex cyclic $n$-gons with rational side lengths and rational area, up to congruence. In particular the allowed $c$ are exactly the possible square classes of $4R^2$. Every allowed class occurs in infinitely many rational similarity classes represented by primitive integer side lists (indeed with interior circumcentre).
\end{corollary}
\begin{proof}
The map $x\mapsto(1+\ii x)/(1-\ii x)$ parametrizes the norm-one Gaussian rationals. Its inverse sends $z\ne-1$ to $\Ima z/(1+\Rea z)$ and $-1$ to $\infty$. The norm of $h_n$ is $c$, and its coordinates are rational because $c^{n/2}$ is rational for the permitted choices. The angle conditions give a strictly convex polygon by taking successive central increments $2\theta_j$ on the circle of diameter $\lambda\sqrt c$. Its side and wedge formulas are exactly the displayed formulas; the total area is positive by convexity and rational by the coordinates of the $h_j$.

Conversely, for a given polygon with rational sides and area, Corollary~\ref{cor:galois} gives $t=4R^2\in\Q_{>0}$ and $u_j=w_j/a_j\in\Q$. Write $t=\lambda^2 c$ with $c$ positive squarefree and $\lambda\in\Q_{>0}$. Then $h_j=(u_j+\ii a_j)/\lambda$ has norm $c$ and satisfies $\prod_jh_j=-c^{n/2}$. For odd $n$, Corollary~\ref{cor:odd} gives $c=1$. The identity $c=(u_j/\lambda)^2+(a_j/\lambda)^2$ shows that no prime congruent to $3\pmod4$ divides $c$: at such a prime the valuation of a nonzero sum of two rational squares is even. Conversely every positive squarefree $c$ without such a prime is a sum of two integer squares by the classical two-square theorem, so a choice of $H$ exists. The first $n-1$ quotients $h_j/H$ are norm-one Gaussian rationals, hence have the stated parameters, and the last $h_n$ is determined by the product. The original polygon has the required angle conditions by \eqref{eq:angles}.

The connection with the parametrization of Buchholz and MacDougall \cite[Sections~4.3 and~7.3]{BM} is explicit. Write $c=u_0^2+v_0^2$ with $u_0,v_0\in\mathbb Z$, take $H=v_0+\ii u_0$ and put $x_j=1/p_j$ on $\Q\cup\{\infty\}$, interchanging $0$ and $\infty$. For $j<n$ we obtain
\[
 h_j=(v_0+\ii u_0)\frac{p_j+\ii}{p_j-\ii}
 =\frac{v_0(p_j^2-1)-2u_0p_j}{p_j^2+1}
 +\ii\,\frac{u_0(p_j^2-1)+2v_0p_j}{p_j^2+1}.
\]
Dividing the real and imaginary parts by $\sqrt c$ gives their formulas for $\cos\theta_j$ and $\sin\theta_j$ with $m=c$. Their choice $R=\sqrt m$ corresponds to $\lambda=2$. Their restriction $0<\theta_j\leq\pi/2$ for $j<n$ is achieved by cyclically relabelling the edges so that the unique obtuse half-angle, if present, comes last. Choosing $u_0\leq0$ avoids $p_j=\infty$, since that value gives $h_j=H$ whereas $\Ima h_j>0$. The condition on the angle sum fixes $\theta_n=\pi-\sum_{j<n}\theta_j$.

For each permitted $c$, multiplying the dense set of norm-one Gaussian rationals by $H$ gives a dense set on the circle of radius $\sqrt c$. Choose $h_1,\ldots,h_{n-1}$ with arguments arbitrarily close to $\pi/n$. Then $h_n$ has argument close to $\pi/n$ and the sum of the principal arguments is $\pi$ (it is an odd multiple of $\pi$, and is sufficiently close to $\pi$). All angles are acute on a sufficiently small neighbourhood. Varying one of the first $n-1$ angles gives infinitely many different ordered angle lists, even after quotienting by the finite dihedral action. Such lists determine similarity classes, and clearing denominators and dividing by the side gcd gives a primitive integer side list in each class. Rationality of the area is preserved by the rational scaling. This proves the last assertion.
\end{proof}

\section{Integral side lengths and local restrictions}\label{sec:integral}
Integrality of area and even perimeter for integer-sided rational-area triangles, cyclic quadrilaterals, pentagons and hexagons are recorded in \cite[Sections~3--6]{BM}. The rational-coordinate conclusion gives a uniform proof for every order, with an additional denominator restriction.
\begin{theorem}\label{thm:integral}
Let $P$ be a convex cyclic polygon with integer side lengths and rational area. Then $K\in\mathbb Z$ and its perimeter is even. Every squared vertex distance, and every vertex distance which is rational, has reduced denominator divisible only by primes congruent to $1\pmod4$.
\end{theorem}
\begin{proof}
By Corollary~\ref{cor:coords}, choose rational Cartesian coordinates for the vertices, with the first vertex at the origin. Write the rational edge vector as $(x,y)$, so $x^2+y^2=a_i^2\in\mathbb Z$. For an odd prime $p\equiv3\pmod4$, if $m=\min(v_p(x),v_p(y))<0$ (with $v_p(0)=+\infty$), then $v_p(x^2+y^2)=2m<0$, because $-1$ is not a square modulo $p$. For $p=2$ the valuation is $2m$ or $2m+1$ (after scaling to one or two odd coordinates), again negative if $m<0$. Both contradict integral edge length. Thus every edge coordinate, and hence every vertex coordinate, is integral at all these primes. Every squared distance has the same integrality, and so does a distance itself if rational.

At $p=2$, reduction of edge coordinates gives $a_i\equiv x_i+y_i\pmod2$. Summing and using closure shows even perimeter. Also, the residues of the two edge coordinates cannot both equal $1$, since their squared sum would be $2\pmod4$, not a square. Let $(X_i,Y_i)$ be the vertex coordinates and $(x_i,y_i)=(X_{i+1}-X_i,Y_{i+1}-Y_i)$. Modulo two in the ring of rational numbers of odd denominator,
\[
 2K=\sum_i(X_i y_i-Y_i x_i)\equiv\sum_i(X_{i+1}Y_{i+1}-X_iY_i-x_i y_i)=0.
\]
Hence $K$ is integral at $2$. Finally the monicity of the generalized Heron polynomial with integral coefficients in the squared side lengths \cite{Varfolomeev,Pak,Maley} implies $16K^2$ is an algebraic integer. Since $K$ is rational, $16K^2\in\mathbb Z$, and consequently $4K\in\mathbb Z$. Together with $2$-integrality this forces $K\in\mathbb Z$.
\end{proof}
\begin{remark}
The denominator conclusion is a prime-support statement, not a squarefreeness assertion or a classification of all possible exponents. It applies to odd and even orders. The proof of integral area uses the established monicity theorem; the complex-fibre result itself does not require it.
\end{remark}

\section{Exact local chord denominators}\label{sec:local}
We now sharpen Section~\ref{sec:integral} from a restriction on prime support to exact valuations, sharp bounds, and a simultaneous converse construction. In this section the side lengths are positive integers, the area is rational and $t=4R^2$. By Corollary~\ref{cor:galois}, $t,w_i,u_i$ are rational. The use of Gaussian prime factors in angle relations goes back to St{\o}rmer (see \cite[Section~2]{CRS}); Huber \cite{Huber} uses imaginary quadratic arithmetic to study integer-sided cyclic polygons of fixed integer radius. Here the focus is the denominators of individual chords and simultaneous local realization, not extremal edge counts.

For a prime $p\equiv1\pmod4$, choose one root of $-1$ in $\Q_p$ and thereby an embedding $\Q(\ii)\hookrightarrow\Q_p$. Extend $v_p$ by this embedding, with $v_p(p)=1$. Set
\begin{equation}\label{eq:walk}
 z_i=\frac{u_i+\ii a_i}{u_i-\ii a_i}\in\Q(\ii),\qquad
 e_i=v_p(z_i),\qquad h=v_p(t),\qquad
 S_j=\sum_{i=1}^j e_i,\quad S_0=0.
\end{equation}
The $z_i$ have norm one, their product is one, and hence $S_n=0$. Switching the embedding changes all the signs $e_i$ and $S_j$ but not the chord denominator data. We call $(S_0,\ldots,S_n)$ the valuation walk. All chord squares are rational by Theorem~\ref{thm:main}.

\begin{theorem}[Exact denominator formula]\label{thm:localwalk}
If $h\leq0$, every chord square is integral at $p$. If $h>0$, then
\begin{equation}\label{eq:walkconditions}
 |e_i|\leq h,\qquad e_i\equiv h\pmod2,\qquad \sum_i e_i=0.
\end{equation}
If $h>0$ and the side lengths are primitive (their greatest common divisor is $1$), then $\max_i|e_i|=h$. When $h>0$, for every $1\leq i<j\leq n$ the exponent of $p$ in the reduced denominator of $d_{ij}^2$ is
\begin{equation}\label{eq:localdenom}
 \boxed{\max\{0,|S_{j-1}-S_{i-1}|-h\}.}
\end{equation}
In particular, if $m=\min(j-i,n-j+i)$ and $h_+=\max(h,0)$, then
\begin{equation}\label{eq:denombound}
 v_p(d_{ij}^2)\geq-(m-1)h_+.
\end{equation}
For a rational chord length the denominator exponent is half that for its square. All chord squares are integers if and only if, at every split prime with $v_p(t)>0$, the oscillation $\max_j S_j-\min_j S_j$ is at most $h$.
\end{theorem}
\begin{proof}
For an interval of boundary edges let $z=\prod_{\ell=i}^{j-1}z_\ell$, and $E=v_p(z)=S_{j-1}-S_{i-1}$. Chord geometry gives
\begin{equation}\label{eq:pchord}
 d_{ij}^2=\frac{t}{4}(2-z-z^{-1})=-\frac{t(z-1)^2}{4z}.
\end{equation}
Since distinct vertices give $z\ne1$, the valuation is $h-|E|$ if $E\ne0$, and $h+2v_p(z-1)$ if $E=0$. Apply the same formula to the individual edge $a_i$. If $h\leq0$, no $e_i\ne0$ is possible, since $a_i^2$ is integral. The units $z_i$ satisfy $v_p(z_i-1)\geq\max(0,\lceil-h/2\rceil)$, and their products satisfy the same bound. Thus all chord squares are integral.

If $h>0$, an edge with $e_i\ne0$ has $2v_p(a_i)=h-|e_i|$, and an edge with $e_i=0$ has $2v_p(a_i)=h+2v_p(z_i-1)$, forcing even $h$ in that case. These give \eqref{eq:walkconditions}. In the primitive case some $a_i$ is a $p$-unit, necessarily with $|e_i|=h$. For any interval with $E=0$ the chord square is integral; for $E\ne0$ its valuation is $h-|E|$. This proves \eqref{eq:localdenom}. The complementary interval has valuation sum $-E$, so $|E|\leq mh$ by the edge bound. The prime-support restriction of Section~\ref{sec:integral} handles $2$ and nonsplit primes. Finally $S_n=S_0$ and the maximum of all absolute interval sums is the oscillation of the walk. This proves the integrality criterion.
\end{proof}

\begin{theorem}[Simultaneous realization of valuation walks]\label{thm:realizewalk}
Fix $n\geq3$, and a finite set $\mathcal P$ of primes congruent to $1$ modulo $4$. For each $p\in\mathcal P$, prescribe a positive integer $h_p$ and integers $e_{p,1},\ldots,e_{p,n}$ satisfying
\begin{equation}\label{eq:prescribed}
 \sum_i e_{p,i}=0,\qquad |e_{p,i}|\leq h_p,\qquad
 e_{p,i}\equiv h_p\pmod2,\qquad \max_i|e_{p,i}|=h_p.
\end{equation}
If $n$ is odd, assume $h_p$ is even for all prescribed primes. Then there exists a primitive integer-sided convex cyclic $n$-gon with rational (in fact integer) area and interior circumcentre such that $v_p(t)=h_p$ and its valuation increments are exactly $e_{p,i}$ at all prescribed primes, with the chosen embeddings. There are infinitely many distinct primitive similarity classes realizing these local data. More generally, in even order the positive square class of $t$ may be prescribed as any positive squarefree integer $c$ with no prime factor congruent to $3$ modulo $4$ and with $v_p(c)\equiv h_p\pmod2$ on $\mathcal P$; in odd order take $c=1$. The construction makes no restriction on extra denominator primes outside $\mathcal P$.
\end{theorem}
\begin{proof}
The odd-order parity condition is necessary since $D$ is rational by Corollary~\ref{cor:odd} and $t=D^2$. In all orders $t=u_i^2+a_i^2$, so its positive square class cannot contain a prime congruent to $3$ modulo $4$ (use the valuation of a sum of two rational squares). In even order choose $c$ as stated; at least one choice exists, namely the product of the prescribed primes with odd $h_p$. Choose a Gaussian rational $H_0$ of norm $c$ using the sum-of-two-squares theorem. For each $p\in\mathcal P$, choose the Gaussian prime $\pi_p$ of norm $p$ compatible with the embedding in \eqref{eq:walk}, so $v_p(\pi_p)=1$ and $v_p(\overline\pi_p)=0$. Let $e_{0,p}=v_p(H_0/\overline H_0)$; then $e_{0,p}\equiv v_p(c)\pmod2$. The norm-one Gaussian numbers $\pi_p/\overline\pi_p$ have valuation one at $p$ and zero at the other prescribed primes.

The norm-one Gaussian rationals which are units at every prescribed split place are dense in the complex unit circle. Indeed $(1+\ii r)/(1-\ii r)$, for $r\in\Q$ with $v_p(r)>0$ at every $p\in\mathcal P$, are such units; those rational $r$ are real-dense, by taking numerators divisible by $\prod_{p\in\mathcal P}p$ and arbitrarily large denominators coprime to that product. The rational circle parametrization proves the density assertion.

For each $i<n$ choose a Gaussian rational
\[
 H_i=H_0\prod_{p\in\mathcal P}
 \left(\frac{\pi_p}{\overline\pi_p}\right)^{(e_{p,i}-e_{0,p})/2} V_i,
\]
where $V_i$ is a norm-one Gaussian rational unit at the prescribed places. Then $|H_i|=\sqrt c$, and $v_p(H_i/\overline H_i)=e_{p,i}$. By density we can choose the arguments of all $H_i$ arbitrarily close to $\pi/n$. Put
\[
 H_n=-\frac{c^{n/2}}{\prod_{i=1}^{n-1}H_i}.
\]
This is Gaussian rational: $n$ is even or $c=1$. Its norm is $c$, its argument can be taken close to $\pi/n$, and the arguments $\theta_i$ of all $H_i$ can be chosen in $(0,\pi/2)$ with sum $\pi$. Its prescribed valuation increment follows from $\sum_i e_{p,i}=0$. Now put $a_i'=\Ima H_i$, $u_i'=\Rea H_i$. These are positive rationals and define a convex cyclic polygon of diameter $\sqrt c$ with rational area $\sum_i a_i'u_i'/4$. Its valuation increments are exactly the prescribed ones.

Scale all lengths by a positive rational $\lambda$ so that the resulting side lengths are primitive integers (clear denominators and divide by their common divisor). At a prescribed prime, apply \eqref{eq:pchord} before scaling with $t=c$. If $e_{p,i}\ne0$, then $2v_p(a_i')=v_p(c)-|e_{p,i}|$; if $e_{p,i}=0$, then $2v_p(a_i')\geq v_p(c)$. Thus \eqref{eq:prescribed} implies
\[
 2\min_i v_p(a_i')=v_p(c)-h_p.
\]
Primitivity after scaling forces $v_p(\lambda)=-\min_i v_p(a_i')$, so $v_p(\lambda^2c)=h_p$. Scaling does not change the rotations or their valuations. The area after scaling is rational and is integral by Theorem~\ref{thm:integral}. The square class of $t=\lambda^2c$ is $[c]$. Finally the choices of each of the first $n-1$ arguments are dense in intervals, and changing one argument while fixing the others produces infinitely many different ordered lists of angles, hence infinitely many distinct similarity classes. Quotienting by the finite dihedral action still leaves infinitely many. This proves the converse.
\end{proof}

\begin{corollary}[Sharp exponents, including intermediate values]\label{cor:sharplocal}
Fix a split prime $p$, a positive integer $h$, and a chord of shorter boundary span $m\leq\lfloor n/2\rfloor$. Assume $h$ is even in odd order. Among primitive integer-sided convex cyclic polygons of rational area with $v_p(t)=h$, the possible exponents in the reduced denominator of the chord square are precisely
\begin{equation}\label{eq:exponents}
 \{0\}\ \cup\ \{r\in\mathbb Z:1\leq r\leq(m-1)h,\quad r\equiv(m-1)h\pmod2\}.
\end{equation}
In particular the bound \eqref{eq:denombound} is sharp for every allowed $n,h,m$. Arbitrarily prescribed such exponents for the same chord at finitely many split primes can be realized simultaneously.
\end{corollary}
\begin{proof}
Necessity follows from \eqref{eq:walkconditions}--\eqref{eq:localdenom}, since an interval of $m$ edges has sum of parity $mh$. For a positive permitted exponent $r$, choose the sum of the first $m$ increments to be $M=h+r\leq mh$, set the first increment to $h$, and choose the remaining $m-1$ increments in the arithmetic progression $-h,-h+2,\ldots,h$ with sum $M-h$. The sums of $k$ terms of this progression fill the entire progression $-kh,-kh+2,\ldots,kh$. Indeed, starting with all terms equal to $-h$, one can increase one term at a time by $2$ until all equal $h$. Choose the complementary $n-m$ increments in the same progression with sum $-M$: the magnitude bound holds since $m\leq n-m$, and the parity agrees because $nh$ is even. The resulting sequence has maximum absolute increment $h$. To realize exponent zero, use alternating pairs $(h,-h)$ in the cyclic list, and append a zero when $n$ is odd (then $h$ is even). Every consecutive interval has sum of magnitude at most $h$. Apply Theorem~\ref{thm:realizewalk}, cyclically relabeling the interval if needed. The simultaneous assertion follows from the simultaneous realization in that theorem.
\end{proof}

\begin{example}[Exact equality in even and odd order]\label{ex:localsharp}
For the quadrilateral with $H_i=2+\ii,2+\ii,1+2\ii,1+2\ii$, the side lengths are $(1,1,2,2)$, $t=5$ and $K=2$. At the embedding $\ii\equiv-2\pmod5$, its increments are $(1,1,-1,-1)$, and the first span-two chord has square $16/5$. This is the odd-$h$ case of the sharp bound.

For an odd-order example, choose the first six norm-one half-angle factors to be three copies of $(63+16\ii)/65$ followed by three copies of $(56+33\ii)/65$, and take the seventh factor to be minus the inverse of their product. All seven arguments are acute and sum to $\pi$. Clearing the denominators of the imaginary parts gives the primitive side list
\[
 (5940688,5940688,5940688,12252669,12252669,12252669,17278205),
\]
with diameter $24134045$ and area $368076464192808$. At $p=5$ choose $\ii\equiv2\pmod5$; the increments are $(2,2,2,-2,-2,-2,0)$ and $h=2$. The chord spanning the first three edges has length $409555952/25$, and hence its square has denominator $5^4$, attaining the sharp bound $2h=4$. To check the angle condition, the product of the two distinct factors is $(120+119\ii)/169$. Its argument lies in $(\pi/6,\pi/3)$, so the first six arguments sum to a number in $(\pi/2,\pi)$. The seventh argument is therefore acute.
\end{example}

\section{Examples and the role of convexity}\label{sec:boundaryexamples}
The following examples illustrate the scope of the field theorem, including the difference between rational squared sides and rational sides, and the necessity of the convex boundary order.

\begin{example}[Squared-side data]
A right triangle with legs $\sqrt2,\sqrt3$ has hypotenuse $\sqrt5$, $K^2=3/2$ and $t=5$. All squared lengths and $K^2$ are rational although none of the three lengths is rational. The class $[4R^2K^2]=[15/2]=[30]$ agrees with $[2\cdot3\cdot5]$ in \eqref{eq:class}.
\end{example}

\begin{example}[Exterior circumcentre]\label{ex:exterior}
Set $D=1$ and choose $\sin\theta=7/25$, $\cos\theta=24/25$. The half-angles $(\theta,\theta,\theta,\theta,\pi-4\theta)$ define a convex pentagon with exterior circumcentre: $0<\theta<\pi/4$ and $\Rea(24+7\ii)^4=164833>0$ give $4\theta<\pi/2$. Its sides are
\[
 (7/25,7/25,7/25,7/25,354144/390625).
\]
The last signed radial parameter and the area are respectively
\[
 u_5=-\frac{164833}{390625},\qquad K=\frac{26421970512}{152587890625}.
\]
The two-point description of Theorem~\ref{thm:fibre} applies also in this exterior case. The exact ideal of Theorem~\ref{thm:gb} has $t=1$ and $r_i=a_iu_i/(4K)$, with negative last coefficient.
\end{example}

\begin{example}[Failure for a nonconvex closed chain]\label{ex:nonconvex}
For diameter $D=5$, choose $\alpha,\beta,\gamma\in(0,\pi/2)$ with
\[
 \sin\alpha=1/5,\qquad \sin\beta=3/5,\qquad \sin\gamma=4/5.
\]
Then $\beta+\gamma=\pi/2$. The signed half-angle increments $(\alpha,\beta,-\alpha,\gamma,\pi/2)$ sum to $\pi$, giving a closed chain of sides $(1,3,1,4,5)$. Its five vertex half-arguments modulo $\pi$ are $0,\alpha,\alpha+\beta,\beta,\pi/2$, which are distinct since $0<\alpha<\beta<\alpha+\beta<\pi/2$. The two $\alpha$-contributions cancel in the area sum, and the $\beta$- and $\gamma$-contributions are both $12$; the signed area is $6$. But the chord from the first to the third vertex has square
\[
  \bigl(5\sin(\alpha+\beta)\bigr)^2=\frac{232+48\sqrt6}{25}\notin\Q.
\]
Thus rational sides and nonzero rational signed area do not suffice for the field equality without convex boundary order. The example does not contradict either decomposability conjecture in its convex setting.
\end{example}

\Needspace{16\baselineskip}
\subsection*{Exact computational checks}
Table~\ref{tab:checks} records the reduced Gr\"obner bases of Theorem~\ref{thm:gb} computed from the squared side lengths and $K^2$ alone. Each basis consists of $T-t$, the $W_i-r_iZ$ and $Z^2-q$. In the last row, $A=244140625/629094536$ and $B=-86866991/157273634$.
\begin{table}[H]
\centering
\small
\begin{tabular}{@{}llll@{}}
\toprule
Side lengths & $q$ & $t$ & $(r_1,\ldots,r_n)$\\
\midrule
$(3,4,5)$ & $576$ & $25$ & $(1/2,1/2,0)$\\
$(1,1,1,1)$ & $16$ & $2$ & $(1/4,1/4,1/4,1/4)$\\
$(7,7,15,15,24)$ & $1218816$ & $625$ & $(7/46,7/46,25/92,25/92,7/46)$\\
Example~\ref{ex:exterior} & $16K^2$ & $1$ & $(A,A,A,A,B)$\\
\bottomrule
\end{tabular}
\caption{Exact checks of the specialized reduced Gr\"obner basis.}
\label{tab:checks}
\end{table}
The right triangle has a diameter edge, and the square has irrational diagonals. Both pentagons have repeated sides. The negative coefficient $B$ in the last row reflects the exterior circumcentre.

The supplementary script \texttt{verify\_arithmetic\_rigidity.py} constructs the ideal over $\Q$ and computes its reduced basis in the lexicographic order $T>W_1>\cdots>W_n>Z$ using SymPy~1.14.0. It also checks the parameter conversion in Corollary~\ref{cor:eulercomplete} and the arithmetic examples in Sections~\ref{sec:extension}, \ref{sec:local}, \ref{sec:boundaryexamples} and Appendix~\ref{sec:pentagon}. All computations use exact arithmetic. OpenAI Codex (GPT-6) generated the script from the formulas and numerical data in the manuscript. The proofs are independent of these computations.

\appendix
\section{Diagonal recovery for Robbins pentagons}\label{sec:pentagon}
We use strict concavity to identify the double root of the quartic in \cite[Lemma~1]{MatsumotoEtAl} and \cite[Theorem~1]{BB}. This gives a proof independent of Section~\ref{sec:complex}.
\begin{theorem}[Quartic recovery of a pentagon diagonal]\label{thm:quartic}
Let the consecutive sides of a convex cyclic pentagon be $a,b,c,d,e>0$ and let $x_0$ be the diagonal cutting off the triangle with sides $a,b,x_0$. Set $q=16K^2$ and
\begin{align*}
 H(X)&=-X^4+2(a^2+b^2)X^2-(a^2-b^2)^2,\\
 B_4(X)&=(c+d+e-X)(X-c+d+e)\\
 &\hspace{15mm}\cdot(X+c-d+e)(X+c+d-e),\\
 f(X)&=(q+H(X)-B_4(X))^2-4qH(X).
\end{align*}
Then $f$ has degree four, exactly one real root $x_0$, and that root has multiplicity two. Its monic gcd with $f'$ is $X-x_0$. Thus, for any real subfield $L$ containing $a,b,c,d,e,K^2$, all five diagonals belong to $L$.
\end{theorem}
\begin{proof}
Heron's and Brahmagupta's formulae give $4K=\sqrt{H(x_0)}+\sqrt{B_4(x_0)}$, with both summands positive. This implies $f(x_0)=0$. The expansion
\[
 B_4(X)=-X^4+2(c^2+d^2+e^2)X^2+8cdeX+C_0
\]
with $C_0=2(c^2d^2+d^2e^2+e^2c^2)-c^4-d^4-e^4$ shows the fourth-degree coefficient of $f$ is $4q+4(a^2+b^2-c^2-d^2-e^2)^2>0$.

Set $y=X^2\geq0$, $h(y)=H(\sqrt y)$ and $b_4(y)=B_4(\sqrt y)$. Both are strictly concave: on $y>0$, $h''=-2$ and $b_4''=-2-2cde/y^{3/2}$. Their common nonnegative domain is an interval (by continuity at zero). On it $G(y)=\sqrt{h(y)}+\sqrt{b_4(y)}$ is strictly concave, with strictly negative second derivative wherever both radicands are positive and $y>0$.

The point $y_0=x_0^2$ is interior and $G'(y_0)=0$. The strict polygon inequalities persist near $x_0$, so the triangle and convex cyclic quadrilateral exist \cite{Pinelis,KSS} and can be glued on opposite sides of their common edge $x$, giving a closed pentagon of the prescribed sides and area $(\sqrt{H(x)}+\sqrt{B_4(x)})/4$. Lemma~\ref{lem:max} gives a local maximum at $x_0$. Hence strict concavity gives $G(y)\leq 4K$, with equality only at $y_0$.

If $z\in\R$ is a root of $f$, its defining equation and the equivalent expression $(q+B_4-H)^2-4qB_4=0$ imply $H(z),B_4(z)\geq0$. Moreover $q=(\sqrt{H(z)}\pm\sqrt{B_4(z)})^2$, so $4K\leq\sqrt{H(z)}+\sqrt{B_4(z)}$. For $z\geq0$ the strict maximum gives $z=x_0$. If $z<0$, then $H(|z|)=H(z)$ and $B_4(|z|)-B_4(z)=16cde|z|>0$. The same inequality would imply $4K<G(z^2)\leq4K$, impossible.

Near $x_0$, factor $f=(q-(\sqrt H+\sqrt{B_4})^2)(q-(\sqrt H-\sqrt{B_4})^2)$. The first factor has zero first derivative and strictly positive second derivative at $x_0$, since $G''(y_0)<0$ and $x_0>0$. The second is positive there, equal to $4\sqrt{H(x_0)B_4(x_0)}$. Thus $x_0$ is exactly double. The two remaining roots are a distinct nonreal conjugate pair, so $\gcd(f,f')$ is monic linear. If $f\in L[X]$, the gcd is in $L[X]$, yielding $x_0\in L$. The same argument applies to each of the five diagonals.
\end{proof}
\begin{corollary}
For a cyclic pentagon with sides in a real subfield $L$, the conditions $K^2\in L$ and all diagonals in $L$ are equivalent. In this case $KR,R^2\in L$ and $L(K)=L(R)$.
\end{corollary}
\begin{proof}
One direction is Theorem~\ref{thm:quartic}. Conversely triangulate the pentagon using two noncrossing diagonals, and let $M_j$ be the three products of triangle side lengths. The common circumradius gives $4KR=\sum_jM_j\in L^\times$. Heron's formula and the triangle circumradius formula give $R^2\in L$, so $K^2\in L$ and the two simple extensions coincide.
\end{proof}

\begin{example}[A classical Robbins pentagon]
For the pentagon of sides $(7,7,15,15,24)$ and area $276$, listed in \cite[Table~2, p.~35]{BM}, the squared-side system gives $q=1218816$, $t=625$, and
\[
 u=(24,24,20,20,7),\qquad w=(168,168,300,300,168).
\]
The half-angles sum to $\pi$. The five successive span-two chord lengths are
\[
 336/25,\quad 20,\quad 24,\quad 117/5,\quad 25.
\]
For the first chord the quartic above factors as
\[
 f(X)=1024(25X-336)^2(13X^2+600X+9216),
\]
where the last factor has discriminant $-119232$. Hence its monic gcd with its derivative is $X-336/25$.
\end{example}

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{Data and code availability}
All input data appear in the article. The supplementary Python script includes instructions for reproducing Table~\ref{tab:checks} and the arithmetic checks. No external dataset is required.

\section*{Declaration of generative AI and AI-assisted technologies in the manuscript preparation process}
During preparation of earlier drafts, the author used generative AI tools, including ChatGPT (OpenAI, GPT-6.2), to assist with literature searches and comparisons, proof strategies and arguments, the construction of examples, verification code and exposition. OpenAI Codex (GPT-6) assisted with the present revision, including checks of references and calculations, the exposition of the parameter correspondence and the preparation of the supplementary script. The author is responsible for reviewing all AI-assisted material and takes full responsibility for the proofs, computations, references and final text.

\end{document}